\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,graphicx,fancyhdr}
\usepackage[hidelinks,pdftitle={How fast does resistance curvature converge? Tree exchanges and iterated logarithms in conformal flow},pdfsubject={Discrete differential geometry and asymptotic analysis},pdfkeywords={effective resistance, spanning trees, curvature flow, iterated logarithms}]{hyperref}
\newcommand{\R}{\mathbb R}

\newcommand{\Vtx}{\mathcal V}
\newcommand{\Edge}{\mathcal E}
\newcommand{\bref}{b_{\infty}^{*}}
\newcommand{\crit}{\sigma_*}
\newcommand{\RR}{\mathcal R}

\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\calT}{\mathcal T}
\newcommand{\calC}{\mathcal C}
\newcommand{\one}{\mathbf 1}

\newcommand{\co}{\operatorname{conv}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\ri}{\operatorname{ri}}

\newcommand{\proj}{\operatorname{proj}}
\newcommand{\diag}{\operatorname{diag}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}
\newtheorem{prop}{Proposition}
\newtheorem{cor}{Corollary}
\theoremstyle{definition}
\newtheorem{example}{Example}
\newcommand{\sref}[1]{Section~\ref{#1}}
\newcommand{\tref}[1]{Theorem~\ref{#1}}
\begin{document}
\begin{center}
{\LARGE\bfseries How fast does resistance curvature converge?\par}
\medskip
{\large Tree exchanges and iterated logarithms in conformal flow\par}
\medskip
{\small Second version}
\end{center}

\begin{abstract}
We study how fast the prescribed conformal resistance curvature flow of Chen and Hua approaches its limiting curvature. We obtain a finite expansion of the curvature error in the derivatives of iterated logarithms. The remainder is controlled by the smallest eigenvalue of a limiting covariance block and the slack of the final constraints. Graph examples attain both the spectral exponent and the logarithmic loss at resonance. After subtracting the linear drift and the corresponding iterated logarithms, the conformal factor converges with finite total variation. Given the two relevant faces, the rate vectors can be recovered from single exchanges at one spanning tree. We construct planar biconnected bipartite graphs with arbitrarily many scales, and a separate family of maximum degree four. For graphs built from directed comparisons, we characterize all leading constants of the selected conductance ratios. Layer balances and products around cycles determine these constants uniquely. Bridges in the successive contracted graphs identify the constants independent of the background conductances.
\end{abstract}

\section{A rate question at the boundary}
A weighted graph may approach a prescribed curvature without any positive choice of edge conductances attaining it. Which edges must then separate in scale? Does the curvature error have a universal leading direction? Is a single power of time enough to compare the conductances?

We answer these questions for the conformal flow of Chen and Hua \cite{CH}. We use the normalized vertex resistance curvature of Devriendt and Lambiotte \cite{DL} on a finite, connected, simple graph $G=(\Vtx,\Edge)$ with at least two vertices. Fix $c^0_{ij}>0$ on every edge and set
\begin{equation}\label{flow}
 c_{ij}(f)=c^0_{ij}\exp(-(f_i+f_j)/2),\qquad
 \dot f=P-p(f),\qquad
 p_i(f)=1-\frac12\sum_{j\sim i} c_{ij}(f)R_{ij}(f),
\end{equation}
where $R_{ij}$ denotes effective resistance. The target $P$ is an arbitrary real vector. In particular, our examples of deep hierarchies allow negative target entries.

For each spanning tree $T\in\calT$, set $q_T=\one-\deg_T/2$ and $w_T=\prod_{e\in T}c_e^0$. The tree formula is
\begin{equation}\label{trees}
 p(f)=\frac{\sum_T q_T w_T\exp\langle q_T,f\rangle}
             {\sum_T w_T\exp\langle q_T,f\rangle},
 \qquad \calC=\co\{q_T:T\in\calT\}.
\end{equation}
Indeed $c_{ij}R_{ij}$ is the probability that the edge belongs to a random tree with law proportional to the product of conductances \cite{CH,DL}. The tree weights share the factor $\exp(-\langle\one,f\rangle)$, which cancels. The field and its derivative are bounded, so solutions exist uniquely for all forward times.

An eight-vertex example in \sref{liftsec} has two conductance ratios asymptotic to $2/t$ and a third asymptotic to $4/(t\log t)$. The leading term of $\|p(f(t))-P_*\|$ detects only the first scale.
\clearpage
\subsection*{Main results}
Let $P_*=\proj_{\calC}P$ be the Euclidean projection, $a=P-P_*$, and let $F$ be the smallest face of $\calC$ containing $P_*$. Define the exposed face $E=\{q\in\calC:\langle a,q-P_*\rangle=0\}$, taking $E=\calC$ for $a=0$. We have $F\subseteq E$. For sufficiently large $t$, put
\[
 L_0=t,\quad L_j=\log L_{j-1},\qquad
 r_0=1,\quad r_j=L'_j=\prod_{k=0}^{j-1}L_k^{-1}\quad(j\ge1).
\]
In particular, $r_1=1/t$ and $r_2=1/(t\log t)$. The vector $a$ is the linear drift in \cite[Theorem~1.2]{CH}.

\begin{thm}[Quantitative rates]\label{main}
There are pairwise orthogonal nonzero vectors $v_1,\ldots,v_d$, perpendicular to $a$, determined by $E,F$ and the tree vectors alone. For every positive background and every initial value, there is a constant vector $b$ such that
\begin{align}
 f(t)&=ta+\sum_{j=1}^d v_j L_j(t)+b+\RR(t),\label{state}\\
 P_*-p(f(t))&=\sum_{j=1}^d v_j r_j(t)+\RR'(t).\label{speed}
\end{align}
The depth satisfies $d\le\dim E-\dim F$. It vanishes exactly when $E=F$, in which case $\RR$ and $\RR'$ decay exponentially. If $d>0$, then with $\crit>0$ and $\nu\in\{0,1\}$ as in \eqref{sigmastar},
\begin{equation}\label{rest}
 \|\RR(t)\|+\frac{\|\RR'(t)\|}{r_d(t)}
      =O\big((1+L_d(t))^\nu L_{d-1}(t)^{-\crit}\big).
\end{equation}
Consequently $\int^\infty\|\RR'(t)\|\dd t<\infty$ and, for $d>0$,
$\lim_{t\to\infty}t\|p(f(t))-P_*\|=\|v_1\|$.
\end{thm}

\begin{thm}[Reduction to exchanges]\label{red}
Given $E,F$ and one spanning tree $T_0$ with $q_{T_0}\in F$, all $v_j$ can be computed by the recursion of \sref{recursive} using the single exchanges $T_0-e+g$ with $q_{T_0-e+g}\in E$. At most $(|\Vtx|-1)(|\Edge|-|\Vtx|+1)$ candidate exchanges need be inspected.
\end{thm}

\begin{thm}[Realization]\label{real}
Every depth $d\ge1$ occurs at a vertex target of a planar biconnected bipartite graph on $2^{d+1}$ vertices. For each $1\le j\le d$ a pair of incident edges satisfies
\[
 \frac{c_{\rm alternative}(t)}{c_{\rm selected}(t)}\sim 2^j r_j(t)
\]
for every positive background and every initial condition. Arbitrary depth also occurs on biconnected bipartite graphs of maximum degree four with $-1\le P_i\le1/2$.
\end{thm}

The exponent in \eqref{rest} is the smaller of two numbers. One measures the slack in the final minimum-norm problem, capped at one. The other is the smallest eigenvalue of the last rescaled covariance block. When they coincide, a further logarithm may occur. Equation~\eqref{resonance} identifies its coefficient in the slow eigenspace, and Proposition~\ref{odd} shows that both the spectral exponent and the logarithmic loss can be attained on graphs.

\tref{cycles} further describes exactly which leading coefficients vary with the background in the directed construction. An edge can have a fixed coefficient even when it lies on a cycle involving several layers, as Example~\ref{two} shows.
\clearpage
\subsection*{Earlier results and the scope of the claims}
Chen and Hua \cite[Theorems~1.1--1.2]{CH} identify the attainable set as $\ri\calC$, prove $p(f(t))\to P_*$ and $f(t)/t\to a$, and give exponential convergence for interior targets after fixing the gauge. Our rate problem is most visible when $P$ lies on the relative boundary. Then $a=0$ but $E\ne F$. It also arises for exterior targets whose projection lies on the relative boundary of $E$.

Haiden, Katzarkov, Kontsevich and Pandit \cite[Sections~3--5]{HKKP} give recursive weight gradings for directed graphs and quivers, including arbitrarily deep hierarchies. Soudry et al.\ \cite[Theorem~13]{SHN} give a recursive margin expansion for gradient descent on separable data. Lam's moment-map results \cite[Theorems~1.3--1.5 and Remark~1.6]{Lam} give expansions up to bounded terms, with linear drift in the unstable case. These precedents motivate the recursion below. A bounded or even convergent remainder in position alone does not control its derivative.

Sections~2--4 derive \eqref{rest} for finite weighted lists. Section~5 uses the classical bijective exchange property to reduce the rate calculation. Sections~6--7 treat conductance ratios, including their dependence on the underlying cycles. Sections~8--9 give an edge-flow application and consistency checks.

\section{The recursive minimum-norm problems}\label{recursive}
Temporarily replace the $q_T$ by any finite list $q_i\in\R^n$ with weights $w_i>0$. Repeated points are allowed. Use the same notation for its convex hull, the projection, and the two faces. Set $x_i=P_*-q_i$ and
\begin{equation}\label{field}
 g(f)=\frac{\sum_i w_i x_i\exp(-\langle x_i,f\rangle)}
              {\sum_i w_i\exp(-\langle x_i,f\rangle)} .
\end{equation}
Then $\dot f=a+g(f)$ and $g=P_*-p$. All $\langle a,x_i\rangle$ are nonnegative. Points outside $E$ have strictly positive pairing with $a$.

Set $S_0=\{i:q_i\in F\}$, $V_0=\spn\{x_i:i\in S_0\}$ and $I_1=\{i:q_i\in E\setminus F\}$. Here $0\in\ri\co\{x_i:i\in S_0\}$, where $\ri$ denotes relative interior. At stage $j\ge1$ put
\[
 U_j=(V_0\oplus\cdots\oplus V_{j-1})^\perp,\qquad
 z_i^{(j)}=\proj_{U_j}x_i\quad(i\in I_j).
\]
Use $z_i=z_i^{(j)}$ within stage $j$. If $I_j$ is empty, stop with $d=j-1$. Otherwise set
\begin{equation}\label{qp}
 v_j=\underset{v\in U_j}{\operatorname{arg\,min}}\frac12\|v\|^2
 \quad\text{subject to}\quad \langle v,z_i\rangle\ge1\quad(i\in I_j).
\end{equation}
Call the equality set $A_j$. Among representations $v_j=\sum_{i\in A_j}\lambda_i z_i$, $\lambda_i\ge0$, let $S_j$ be the union of their positive supports. Set
\[
 V_j=\spn\{z_i:i\in S_j\},\qquad I_{j+1}=A_j\setminus S_j .
\]
All indices in $I_j\setminus A_j$ are discarded. It is essential to use the union of supports. A single multiplier representation may have unnecessary zero entries.
\clearpage
\begin{lem}[Well-defined layers]\label{well}
Every nonempty stage is feasible and $v_j$ has a representation positive on all of $S_j$. Each $V_j$ for $j\ge1$ has positive dimension. For $i\in S_j$,
\[
 x_i\in V_0\oplus\cdots\oplus V_j,\qquad
 \langle v_k,x_i\rangle=\begin{cases}1&1\le k\le j,\\0&k>j.\end{cases}
\]
\end{lem}
\begin{proof}
A linear functional exposing $F$ inside $E$, with sign chosen for the $x_i$, vanishes on $V_0$ and is positive on $I_1$. Scaling it gives feasibility. At a feasible stage, the nearest-point condition for the intersection of half-spaces gives $v_j\in\cone\{z_i:i\in A_j\}$. Indeed otherwise separating $v_j$ from that cone gives a feasible first-order descent direction. Averaging finitely many representations makes every allowed coefficient positive simultaneously.

In the cone generated by the active vectors let $C$ be the minimal face containing $v_j$. The listed generators in $C$ are exactly those indexed by $S_j$. One inclusion follows from the face property. For the other, $v_j\in\ri C$ allows subtraction of a small positive multiple of any generator in $C$. A supporting functional exposing $C$ vanishes on $V_j$ and is positive on the remaining active vectors. It may be chosen in $U_j$, proving feasibility at the next stage. All faces used here are polyhedral and therefore exposed.

The pairing identities follow by tracking equalities before an index is selected and using orthogonality thereafter. All the spaces lie in $\spn(E-P_*)$, which is orthogonal to $a$. Since $\dim V_0=\dim F$ and $v_j\ne0$, the dimension bound follows.
\end{proof}

\subsection*{Which terms can affect the velocity?}
Write $B=V_0\oplus\cdots\oplus V_d$, let $\Pi_j$ be the orthogonal projection onto $V_j$, and put
\[
 y(t)=ta+\sum_{j=1}^d v_jL_j(t),\qquad \mathcal S=\bigcup_{j=0}^d S_j .
\]
For $i\in S_j$ the weight $\exp(-\langle x_i,y(t)\rangle)$ equals $r_j(t)$ exactly. If $i$ is discarded at stage $j$ with pairing $1+\delta$, $\delta>0$, that weight is
\begin{equation}\label{slack}
 r_j(t)L_{j-1}(t)^{-\delta}
       \exp\!\left(-\sum_{k>j}\langle v_k,x_i\rangle L_k(t)\right).
\end{equation}
Write $\delta_d$ for the smallest positive slack at stage $d$ among discarded indices, with $\min\varnothing=+\infty$. When $d>0$, for $0<\sigma\le\min(1,\delta_d)$ each discarded term is
\begin{equation}\label{tail}
 O(r_d\ee^{-\sigma L_d})=O(r_d L_{d-1}^{-\sigma}).
\end{equation}
For $j=d$ this follows directly. For $j<d$ the log of the ratio of \eqref{slack} to $r_d$ is $-\delta L_j+O(L_{j+1})$. Since $L_d=o(L_j)$ this suffices. Outside $E$ the terms are exponentially small. The bound is integrable since $L'_d=r_d$.

All estimates hold uniformly within bounded distance of $y$. The denominator in \eqref{field} stays bounded below by the $S_0$ terms there. Restricting both sums to $\mathcal S$ gives a field $g_{\mathcal S}$ with error bounded by \eqref{tail}, or exponentially small if $d=0$.
\clearpage
\section{Tracking a slowly moving balance}
The projected equations run on different time scales. We construct a comparison curve on which the selected terms give precisely the desired velocity, apart from the derivative of a slowly varying correction.

\begin{lem}\label{ref}
There is a smooth bounded $b_*(t)\in B$ converging to $\bref\in B$ such that, for large $t$,
\[
 g_{\mathcal S}(y(t)+b_*(t))=\sum_{j=1}^d r_j(t)v_j,\qquad
 \|b_*'\|=O(r_d/L_{d-1})\quad(d>0).
\]
The limit depends only on the selected data and their weights. For $d=0$ the correction is constant.
\end{lem}
\begin{proof}
Put $s_j=r_j/r_{j-1}=1/L_{j-1}$ for $1\le j\le d$, and regard the $s_j$ as independent variables. For $b\in B$ define
\[
 Z_k(b)=\sum_{i\in S_k} w_i\ee^{-\langle x_i,b\rangle},\qquad
 N_k(b)=\sum_{i\in S_k} w_i x_i\ee^{-\langle x_i,b\rangle},\qquad
 Z(b,s)=\sum_{k=0}^d (s_1\cdots s_k)Z_k(b).
\]
Products over no indices are one. Set $v_0=0$ for this calculation. Multiply the desired balance by $Z$ and divide row $j$ by $r_j$. Lemma~\ref{well} eliminates all terms with $k<j$, so the equations extend smoothly to $s=0$,
\begin{equation}\label{implicit}
 \sum_{k=j}^d(s_{j+1}\cdots s_k)\Pi_j N_k(b)-v_j Z(b,s)=0
 \qquad(0\le j\le d).
\end{equation}
At zero these are triangular in the components $b_j=\Pi_j b$. The first equation minimizes $Z_0$ on $V_0$. It has a unique solution since the $x_i$ on $S_0$ span $V_0$ and have zero in the relative interior of their convex hull. For each $j\ge1$, keeping earlier components fixed, minimize
\[
 Z_j(b)+Z_0(b)\langle v_j,b_j\rangle
\]
in $b_j$. In the linear term $Z_0(b)$ only uses $b_0$. Write $v_j=\sum_{i\in S_j}\lambda_i z_i$ with all $\lambda_i>0$. The objective is a sum of functions $A_i\exp(-u_i)+Z_0\lambda_i u_i$ with $u_i=\langle z_i,b_j\rangle$, $A_i>0$. Each is coercive in its scalar argument. Since the $z_i$ span $V_j$, the sum is coercive with positive definite Hessian. Zero-dimensional rows are omitted.

Thus the Jacobian in $b$ of \eqref{implicit} is block triangular with invertible diagonal at the successive minimizers. The implicit function theorem yields a smooth solution $b=b(s)$. For $j=d$ we have $|s_d'|=r_d/L_{d-1}$. For $j<d$,
\[
 \frac{|s_j'|}{r_d/L_{d-1}}
 =\frac{L_j\cdots L_{d-1}\,L_{d-1}}{L_{j-1}}\longrightarrow0.
\]
The bounded first derivatives of $b(s)$ give the assertion with $\bref=b(0)$.
\end{proof}
\clearpage
\subsection*{A covariance estimate}
Set $\bar f=y+b_*$ and write $h=f-\bar f$. Since $Dg$ is minus a covariance matrix,
\[
 \tfrac12(\|h\|^2)' \le \|h\|\,\|a+g(\bar f)-\bar f'\|.
\]
The last norm is integrable by Lemma~\ref{ref} and \eqref{tail}. Integrating the corresponding inequality for $\|h\|$ gives a bounded tube for every solution. We can therefore use the tail estimate on the solution itself. We get
\begin{equation}\label{error}
 h'=-M(t)h+\rho(t),\quad
 M(t)=-\int_0^1 Dg_{\mathcal S}(\bar f+\theta h)\dd\theta,
 \quad \rho=g(f)-g_{\mathcal S}(f)-b_*'.
\end{equation}
Thus $\rho\in L^1$, with \eqref{tail} for $d>0$ and exponential decay otherwise. The matrix $M$ vanishes on $B^\perp$. With $M_{jk}=\Pi_j M|_{V_k}$, there are constants $c,C>0$ for all large $t$ such that
\begin{equation}\label{blocks}
 M_{jj}\succeq c r_j I_{V_j},\qquad
 \|M_{jk}\|\le C r_{\max(j,k)}.
\end{equation}
Indeed every probability in layer $k$ is between positive multiples of $r_k$ uniformly on the tube. Only layers numbered at least $\max(j,k)$ contribute to the uncentered second moment in block $(j,k)$, and the projected means have sizes $O(r_j)$ and $O(r_k)$. For $j>0$ the layer-$j$ contribution to the diagonal is coercive at scale $r_j$ since its projected vectors span $V_j$. The centering term is $O(r_j^2)$. At $j=0$, use the covariance conditional on $S_0$, whose affine hull is $V_0$. The same inequalities hold after averaging.

\begin{lem}[Convergence of the offset]\label{rates}
For \eqref{error} under \eqref{blocks}, $h$ is convergent to a vector in $B^\perp$, and
\[
 r_j\|\Pi_jh\|\in L^1\qquad(0\le j\le d).
\]
\end{lem}
\begin{proof}
Write $u_j=\|\Pi_j h\|$ and let $D^+$ denote the upper right Dini derivative, including at zeros of $u_j$. Then
\begin{equation}\label{comp}
 D^+u_j\le -c r_j u_j+C\sum_{k\ne j} r_{\max(j,k)}u_k+\|\rho\|.
\end{equation}
For integrability take the weighted sum with weights $K^j$ for a fixed large $K$. In the column of $u_k$, terms with $j<k$ cost at most $C K^k r_k/(K-1)$. Choose $K$ to absorb these with a quarter of the diagonal. Terms with $j>k$ cost $o(K^k r_k)$ because $r_j/r_k\to0$. Thus
\[
 D^+\sum_j K^j u_j\le -\tfrac c2\sum_j K^j r_j u_j+C_K\|\rho\|.
\]
Integration proves the first estimate. It also gives $Mh\in L^1$, hence $h'\in L^1$ and $h$ converges. Since $\int^\infty r_j=\infty$, each projected limit vanishes.
\end{proof}

\clearpage
\section{Rates of the remainder and the curvature Jacobian}
For $i\in S_j$, define
\[
 \lambda_i=\frac{w_i\exp(-\langle x_i,\bref\rangle)}{Z_0(\bref)},\qquad
 C_j=\sum_{i\in S_j}\lambda_i z_i z_i^\top\big|_{V_j},
\]
where $z_i=z_i^{(j)}$ for $j\ge1$ and $z_i=x_i$ for $j=0$. Equation \eqref{implicit} at $s=0$ gives
$\sum_{i\in S_0}\lambda_i=1$ and $\sum_{i\in S_j}\lambda_i z_i=v_j$ including $v_0=0$. Each $C_j$ on a nonzero $V_j$ is positive definite. For $d>0$ set
\begin{equation}\label{sigmastar}
 \gamma=\min(1,\delta_d),\quad\mu=\lambda_{\min}(C_d),\quad\crit=\min(\gamma,\mu),\quad\nu=\mathbf 1_{\{\gamma=\mu\}}.
\end{equation}
In fact $C_d v_d=v_d$ by tightness, so $\lambda_{\min}(C_d)\le1$.

\begin{proof}[Proof of \tref{main}]
By Lemma~\ref{rates}, $b=\bref+\lim h$ gives \eqref{state} with $\RR\to0$. If $d=0$, $\rho$ decays exponentially. On $B=V_0$, \eqref{blocks} implies exponential decay of $\Pi_0 h$ by scalar comparison. On $B^\perp$, integrate the exponentially small derivative from infinity. This gives the two exponential estimates.

Suppose $d>0$. Along the segments in \eqref{error}, the selected probabilities in $S_j$ divided by $r_j$ tend uniformly to $\lambda_i$ since $x_i\in B$ and $\proj_B h\to0$. Thus $M_{dd}/r_d\to C_d$, the centered correction being $O(r_d)$ after division. Fix $0<\sigma<\crit$ and set
\[
 Y_j(t)=\ee^{\sigma L_d}(r_j/r_d)u_j(t).
\]
The logarithmic derivative of the scaling factor is $\sigma r_d+\sum_{\ell=j+1}^d r_\ell$. For $j<d$ this is $o(r_j)$, and for $j=d$ it is $\sigma r_d$. Use \eqref{comp} with the sharper last diagonal bound $M_{dd}\succeq(\lambda_{\min}(C_d)-o(1))r_d I$. By \eqref{tail} there exist $\kappa>0$ and $C'>0$ such that eventually
\[
 D^+Y_j\le r_j\left[-\kappa Y_j+
 C\sum_{k>j}Y_k+C\sum_{k<j}(r_j/r_k)Y_k+C'\right].
\]
At an index maximizing $Y=\max_j K^jY_j$, the weighted first sum costs at most $CY/(K-1)$ and the second at most $o(1)Y$. Take $K$ large, then $t$ large. Whenever $Y$ exceeds a fixed constant, all maximizing derivatives are negative. Hence $Y$ stays bounded, even at ties.

By \eqref{blocks} this gives $\|Mh\|=O(r_d\ee^{-\sigma L_d})$. Equation \eqref{error} gives the same estimate for $\RR'=h'+b_*'$. Integrating from $t$ to infinity shows $\|\RR\|=O(\ee^{-\sigma L_d})$.
\clearpage
\subsection*{The critical exponent}
To reach the exponent $\crit$, take $\crit/2<\sigma<\crit$ in the preceding bounds. Use $\tau=L_d(t)$ as time and put $H=\Pi_d h$. We claim that, for some constant vector $q\in V_d$ and $\eta>0$,
\begin{equation}\label{slow}
 \frac{\dd H}{\dd\tau}=-C_d H+\ee^{-\gamma\tau}q+
 O\big(\ee^{-(\crit+\eta)\tau}\big).
\end{equation}
Indeed, $M_{dd}/r_d=C_d+O(\ee^{-\sigma\tau})$. To see this, on the segments in \eqref{error} the $B$-component of the offset differs from $\bref$ by $O(\ee^{-\sigma\tau})$, since $b_*-\bref=O(\ee^{-\tau})$ and the $Y_j$ are bounded. The layer probabilities divided by $r_j$ have the same error and the centering term costs $O(r_d)$. Multiplication by $H$ thus costs $O(\ee^{-2\sigma\tau})$ in the error. The earlier blocks contribute $O(\ee^{-(1+\sigma)\tau})$ since $r_d/r_j\le\ee^{-\tau}$ for $j<d$.

For clarity, write $\widehat b(s)$ for the implicit solution of \eqref{implicit} and let $I$ consist of the indices discarded at stage $d$ with slack exactly $\gamma$. The forcing vector is
\[
 q=\Pi_d\left[
 \mathbf 1_{\{\gamma=1\}}\,\partial_{s_d}\widehat b(0)
 +\sum_{i\in I}\frac{w_i\ee^{-\langle x_i,b\rangle}}{Z_0(b)}x_i\right].
\]
In fact $s_d=\ee^{-\tau}$, and for $j<d$ both $s_j$ and $\dd s_j/\dd\tau$ decay faster than any exponential in $\tau$. This gives the first contribution from $-b_*'/r_d$ by Taylor expansion. In $g-g_{\mathcal S}$ each discarded probability multiplies $x_i-g_{\mathcal S}(f)$. Here $g_{\mathcal S}(f)=\sum_{j=1}^d r_jv_j-Mh=O(\ee^{-\sigma\tau})$. By \eqref{slack} and the preliminary bound on $\RR$, each probability in $I$ divided by $r_d$ equals the indicated coefficient times $\ee^{-\gamma\tau}(1+O(\ee^{-\sigma\tau}))$. All other discarded terms have strictly faster decay, with a positive exponent gap by finiteness. This proves \eqref{slow}. In particular, the error estimate uses the preliminary exponent only through $2\sigma>\crit$.

Diagonalize $C_d$ and integrate \eqref{slow}. The convolution of $\ee^{-\mu\tau}$ with $\ee^{-\gamma\tau}$ is bounded by a constant multiple of
\[
 W(\tau)=(1+\tau)^\nu\ee^{-\crit\tau}.
\]
Indeed, the convolution equals $(\ee^{-\gamma\tau}-\ee^{-\mu\tau})/(\mu-\gamma)$ for $\mu\ne\gamma$ and $\tau\ee^{-\mu\tau}$ otherwise. The error in \eqref{slow} decays with exponent strictly greater than $\crit$. Hence $\|H\|=O(W)$. When $\mu=\gamma$, writing $Q$ for the orthogonal projection onto the $\mu$-eigenspace gives
\begin{equation}\label{resonance}
 Q\Pi_d\RR=\ee^{-\mu\tau}\big(\tau Qq+O(1)\big),
\end{equation}
since $b_*-\bref=O(\ee^{-\tau})$. If $Qq=0$, the factor $1+\tau$ can be dropped from the bound on $H$.

Finally replace $\ee^{\sigma L_d}$ in $Y_j$ by $1/W$. The last variable is bounded. For $j<d$ the logarithmic derivative of the scaling is still $o(r_j)$, and $\|\rho\|/(r_d W)$ is bounded. The same weighted maximum argument works above a threshold exceeding the weighted last variable. Thus $\|Mh\|+\|\RR'\|=O(r_d W)$, and integration proves \eqref{rest}. This also works with $\nu=0$ if $\mu=\gamma$ and $Qq=0$. The norm limit follows from $r_1=1/t$ and $r_j=o(r_1)$ for $j>1$.
\end{proof}
\clearpage
\begin{example}[Why slack matters]\label{slackexample}
In the finite-list setting take $P=0$, $q_i=0,-1,-(1+\delta)$ with unit weights and $0<\delta<1$. There is one layer with $v_1=1$, $C_1=1$ and $\delta_1=\delta$. For $Y=\exp f$,
\[
 Y'=\frac{1+(1+\delta)Y^{-\delta}}{1+Y^{-1}+Y^{-1-\delta}} .
\]
Since the displayed positive derivative precludes a finite limit for $Y$, $Y'\to1$ and $Y\sim t$. Integrating $Y'-1\sim(1+\delta)t^{-\delta}$ gives
\[
 f(t)=\log t+\frac{1+\delta}{1-\delta}t^{-\delta}+o(t^{-\delta}).
\]
Thus no larger exponent than the slack is possible here. At $\delta=1$, $Y'-1\sim1/t$ and $f-\log t\sim(\log t)/t$, so the factor $1+L_1$ in \eqref{rest} can be necessary. The coefficient also follows from \eqref{resonance}. Here $\widehat b(s)=\log(1-s_1)$ in \eqref{implicit}, so the two contributions to $q$ are $-1$ and $2$. Proposition~\ref{odd} exhibits the same loss on a graph.
\end{example}

\begin{cor}[Weights with a leading constant]\label{weights}
Let $\pi_i(t)$ be the probability assigned to index $i$ in \eqref{field}. For every index, selected or discarded,
\begin{equation}\label{probas}
 \pi_i(t)\sim
 \frac{w_i\exp(-\langle x_i,b\rangle)}{Z_0(b)}
 \exp(-t\langle x_i,a\rangle)\prod_{j=1}^d
 L_{j-1}(t)^{-\langle x_i,v_j\rangle}.
\end{equation}
For any graph edge $uv$,
\[
 c_{uv}(t)\sim c_{uv}^0\ee^{-(b_u+b_v)/2}
 \ee^{-t(a_u+a_v)/2}\prod_{j=1}^d L_{j-1}(t)^{-(v_{j,u}+v_{j,v})/2}.
\]
\end{cor}
\noindent Both follow by substitution of \eqref{state}. For $i\in S_j$, $\pi_i/r_j\to\lambda_i$ since $b-\bref\in B^\perp$. The leading constant for a discarded point may depend on the initial position through that orthogonal component.
\begin{prop}[Scales of the Jacobian]\label{jac}
Along the flow, the eigenvalues of $Dp(f(t))$ consist of $\dim V_j$ eigenvalues of order $r_j$ for each $0\le j\le d$, followed by $\dim B^\perp$ eigenvalues that are $o(r_d)$. After division by $r_j$ the eigenvalues in each nonempty group tend, with multiplicity, to those of $C_j$.
\end{prop}
\begin{proof}
Removing the discarded points and renormalizing changes the covariance in operator norm by $o(r_d)$. The selected covariance vanishes on $B^\perp$. Its diagonal blocks divided by $r_j$ tend to the indicated positive definite matrices by \eqref{probas}. The off-diagonal bounds from \eqref{blocks} hold without averaging. With $D=\diag(r_j^{1/2}I_{V_j})$, the selected covariance on $B$ is
$D(\diag(C_j)+o(1))D$, since each off-diagonal normalized block is $O(\sqrt{r_{\max(j,k)}/r_{\min(j,k)}})$. Sandwiching in the positive definite order by $(1\pm o(1))\diag(r_j C_j)$ and applying the min--max principle proves the claim, including the additive perturbation.
\end{proof}

\clearpage
\section{One tree suffices for the logarithmic rates}
Fix $T_0$ as in \tref{red}. For every edge $g$ outside $T_0$ and every edge $e$ on its tree path define
\begin{equation}\label{exchange}
 \xi_{ge}=q_{T_0}-q_{T_0-e+g}
         =\tfrac12(\one_g-\one_e),
\end{equation}
where $\one_e$ is the vector indicating the two endpoints of $e$. Call an exchange internal to a face if the new tree vector lies in that face.

The matching in the next lemma is the graphic case of Brualdi's one-sided bijective basis exchange property \cite{Brualdi,Bonin}. We give the Hall argument to track the exchanges within the two faces. No simultaneous reverse exchange is needed.

\begin{lem}\label{hall}
For any spanning tree $T$, the difference $q_{T_0}-q_T$ is a sum of single-exchange vectors at $T_0$, one for each edge of $T\setminus T_0$. If $q_T$ belongs to a face containing $q_{T_0}$, all those exchanges are internal to the face.
\end{lem}
\begin{proof}
Match each $g\in T\setminus T_0$ to an edge of $T_0\setminus T$ on its tree path. For a subset $A$ of new edges let $B'$ be the union of the eligible old edges. The forest $(T\cap T_0)\cup A$ has all its edges within components of $(T\cap T_0)\cup B'$, also a forest. Counting ranks gives $|A|\le|B'|$. Hall's theorem yields the matching. Summing \eqref{exchange} telescopes the incidence difference. A functional exposing the face has nonnegative pairing with every summand and zero pairing with the sum, proving the last assertion.
\end{proof}

\begin{proof}[Proof of \tref{red}]
The exchanges internal to $F$ span $V_0=\spn(F-P_*)$ by Lemma~\ref{hall} and the fact that a face is the convex hull of the listed points it contains. Form the first projected list from the vectors \eqref{exchange} internal to $E$ but not to $F$. Indeed $\proj_{V_0^\perp}\xi_{ge}=\proj_{V_0^\perp}x_{T_0-e+g}$ since $P_*-q_{T_0}\in V_0$.

Every full projected gap in the first stage is a sum of one or more vectors from this list. The decomposition follows by matching inside $E$ and removing the terms internal to $F$. At least one term remains, by applying a functional exposing $F$. Thus the unit lower bounds in \eqref{qp} on this list impose the same constraints as the full problem. Equality can occur only for a sum with a single remaining term. Consequently the active projected lists agree up to repetitions. Repetitions do not affect the cone or its minimal face, so every subsequent projected list also agrees up to repetitions. This proves the reduction. There are $|\Edge|-|\Vtx|+1$ choices of $g$ and at most $|\Vtx|-1$ choices of $e$ for each.
\end{proof}

The reduction presupposes the face data. For example, given functionals exposing $E$ and then $F$ inside $E$, one may choose $T_0$ by a lexicographically weighted spanning-tree optimization. For the functional $l$ being maximized, the edge cost being minimized is $l_u+l_v$ on $uv$. The coefficients in \eqref{probas} still require the weights, including contributions from repeated tree vectors.

\paragraph{Implementation.}
At each step, use all active constraints to form a matrix with columns $z_i$. For each index in turn, maximize its coefficient over the nonnegative solutions of the multiplier equation. These linear programs are bounded because taking the inner product with $v_j$ gives $\sum_i\lambda_i=\|v_j\|^2$. Keep the indices with positive optima. This recovers the entire support union even with repeated projected vectors.

\clearpage
\section{Lifting directed graphs into electrical networks}\label{liftsec}
Let $D$ be a finite acyclic orientation of a connected simple graph with $n\ge2$ vertices and $m$ arrows. Call the original vertices terminals. Add a hub $r$ linked to every terminal. For each arrow $e:i\to j$ add a fresh vertex $s_e$ linked to $i$ and $j$. We call $s_e$ a satellite. The result $G(D)$ is undirected. Let $T_0$ consist of all hub edges and the selected attachments $i s_e$, and prescribe $P=q_{T_0}$.

The network is simple and bipartite. Deleting $r$ leaves a subdivision of the connected underlying graph. Deleting a terminal leaves every satellite connected to at least one remaining terminal. Deleting a satellite leaves the hub and all its incident edges. Hence $G(D)$ is biconnected. If $D$ has an outerplanar embedding then $G(D)$ is planar, by placing the hub on the other side of the terminal circle.

Each alternative edge $j s_e$ has three possible exchanges. Put
\[
 \alpha_e=\tfrac12(\mathbf e_j-\mathbf e_i),\qquad
 \beta_e=\tfrac12(\mathbf e_{s_e}-\mathbf e_r),
\]
where $\mathbf e_i$ denotes a coordinate unit vector. Removing $is_e$, $rj$ or $ri$, respectively, gives $\alpha_e$, $\beta_e$ or $\alpha_e+\beta_e$.
\begin{prop}[Directed comparisons]\label{lift}
The target is an exposed vertex realized by just one tree. On the terminals the entire sequence $v_j$ equals the recursion \eqref{qp} on the list $\{\alpha_e\}$ with zero initial space. On the other coordinates $v_1$ takes the values
\[
 v_{1,r}=-2m/(m+1),\qquad v_{1,s_e}=2/(m+1).
\]
All higher vectors vanish there. For every arrow,
\begin{equation}\label{betaratio}
 \frac{c_{j s_e}(t)}{c_{rj}(t)}\sim\frac4{m+1}\,r_1(t).
\end{equation}
\end{prop}
\begin{proof}
A strict topological ordering on the terminals and larger satellite values than the hub give strictly positive pairing with every exchange. Lemma~\ref{hall} then exposes the unique maximizing tree. Now $F=\{P\}$, $E=\calC$ and $V_0=0$. The sum constraints have pairing at least two and disappear. The remaining first problem splits into orthogonal terminal and hub-satellite problems. The latter is the minimum of a sum of squares with $v_{s_e}-v_r\ge2$. Its displayed solution equals $\sum_e(4/(m+1))\beta_e$ with all constraints tight. The $\beta_e$ are independent and have positive multipliers, so this group terminates and the remaining recursion runs only on the terminals.

By Lemma~\ref{hall} and the unit constraints on $v_1$, any tree differing in at least two edges has first pairing at least two. Each $\beta_e$ therefore corresponds to a single tree at unit gap. Its leading probability coefficient in Corollary~\ref{weights} equals its unique multiplier $4/(m+1)$. The probability of $T_0$ tends to one. The ratio of these two tree probabilities is exactly the conductance ratio in \eqref{betaratio}.
\end{proof}

\subsection*{Which conductance ratios have universal constants?}
Run the terminal recursion in Proposition~\ref{lift}. Denote the arrows selected at stage $k$ by $J_k$, their union by $J$, the terminal part of $v_k$ by $u_k$, and their projected half-differences by $z_e^{(k)}$. Write $D_*=(V(D),J)$, keeping isolated vertices. For the arrow $e:i\to j$ put
\[
 A_e(t)=\frac{c_{j s_e}(t)}{c_{i s_e}(t)},\qquad
 \omega_e=\frac{c^0_{j s_e}}{c^0_{i s_e}},\qquad
 \log A_e(t)=\log\omega_e-\langle\alpha_e,f(t)\rangle.
\]
For a traversal of an undirected cycle $C$ of $D_*$, write $\epsilon_{Ce}=1$ for an edge traversed forward, $-1$ for one traversed backward, and zero otherwise. The signed product $\prod_e A_e(t)^{\epsilon_{Ce}}$ equals $\prod_e\omega_e^{\epsilon_{Ce}}$ at every time, since the terminal differences telescope.
\clearpage
For each $k$ form the multigraph $H_k$ by contracting the components of the earlier selected arrows $\bigcup_{l<k}J_l$ and retaining just the arrows of $J_k$, with multiplicities. A bridge is an edge whose removal increases the number of connected components of the underlying undirected multigraph.

\begin{thm}[Leading constants from cycle products]\label{cycles}
For $e\in J_k$ put $\gamma_e=\lim_{t\to\infty} A_e(t)/r_k(t)$. These limits exist and are the unique strictly positive array on $J$ satisfying
\begin{align}
 \sum_{e\in J_k} \gamma_e z_e^{(k)}&=u_k &&\text{for every layer }k,\label{balances}\\
 \prod_{e\in J} \gamma_e^{\epsilon_{Ce}}&=\prod_{e\in J}\omega_e^{\epsilon_{Ce}}
 &&\text{for every cycle }C\text{ of }D_*.\label{invariants}
\end{align}
Every positive array satisfying \eqref{balances} is realized by some positive background. An individual $\gamma_e$ is independent of all background conductances exactly when $e$ is a bridge of $H_k$. All constants are independent of the background exactly when $D_*$ is a forest.
\end{thm}

\begin{proof}
The tree swapping $i s_e$ for $j s_e$ has probability ratio $A_e$ against $T_0$. As $T_0$ has limiting probability one, Corollary~\ref{weights} and the balance in \eqref{implicit} give positive limits and \eqref{balances}. We have $\log \gamma_e=\log\omega_e-\langle\alpha_e,b\rangle$ by \eqref{state} and Lemma~\ref{well}. This proves \eqref{invariants}.

If $\gamma_e'$ is a second solution, the edge function $\log(\gamma_e'/\gamma_e)$ has zero signed sums on cycles. Integration on a spanning forest gives a terminal vector $h$ such that $\log(\gamma_e'/\gamma_e)=\langle\alpha_e,h\rangle$ throughout $J$. Suppose inductively that the two arrays agree on earlier layers. Then $h$ is orthogonal to their half-differences, whose span equals the sum of the earlier selected terminal spaces. Thus $\langle\alpha_e,h\rangle=\langle z_e^{(k)},h\rangle$ on $J_k$. Subtracting the balances and pairing with $h$ gives
\[
 0=\sum_{e\in J_k}(\gamma_e'-\gamma_e)\log(\gamma_e'/\gamma_e).
\]
Each summand is nonnegative, with equality only at $\gamma_e'=\gamma_e$. This proves uniqueness. Conversely, given any positive array satisfying \eqref{balances}, choose $\omega_e=\gamma_e$ on $J$ by setting its alternative attachment to $\gamma_e$ and its selected attachment to one. Other conductances may be one. Existence and uniqueness give the prescribed array.

On the terminals, the orthogonal complement of the earlier selected spaces consists of vectors constant on each contracted component. Thus $z_e^{(k)}$ is half the difference of the endpoint block indicators divided by their respective block sizes. No selected arrow becomes a loop, by feasibility. The kernel of the matrix with these columns is exactly the space of circulations on $H_k$, since the normalized indicators are independent.

A circulation vanishes on each bridge by summing over one side of its cut. A nonbridge lies on an undirected cycle, possibly of length two. Its signed circulation can be added to a positive solution with a sufficiently small nonzero coefficient. Realizability proves the individual criterion. Finally, if $D_*$ is a forest, there are no cycle equations and uniqueness suffices. If it contains a cycle, varying one alternative attachment on that cycle varies the right side of \eqref{invariants}, so some constant must change.
\end{proof}

\clearpage
It suffices in \eqref{invariants} to use the fundamental cycles of a spanning forest. In a single bipartite layer directed from one part to the other, \eqref{balances} fixes row and column sums and the log ratios give diagonal scaling, as in classical matrix scaling \cite[Theorem~3.1]{Idel}. In several layers the cycles belong to $D_*$, while the bridge criterion uses $H_k$.

\begin{example}[One cycle across two layers]\label{two}
Use the six terminals $a_1,a_2,A,b_1,b_2,B$ and the arrows
\[
 a_i\to A,\qquad b_i\to B,\qquad a_i\to B\qquad(i=1,2).
\]
In layer one give each lower-case terminal $-2/3$ and each upper-case terminal $4/3$. Assign $4/3$ to each of the four arrows within the groups and zero to the other two. This gives the asserted vector and all constraints are tight. Summing the balance over the first group shows that both cross-group multipliers must vanish. After contracting the two stars, the two remaining arrows are parallel. Their common projected vector has squared norm $1/6$, so their second coefficients sum to six. In particular,
\[
 R=\frac{\omega_{a_1 B}\omega_{a_2 A}}{\omega_{a_2 B}\omega_{a_1 A}},
 \qquad (\gamma_{a_1 B},\gamma_{a_2 B})=\frac{6}{1+R}(R,1),
\]
where the second formula follows from \eqref{invariants}. The arrows into $A$ have fixed coefficients despite belonging to a cycle of $D_*$.
\end{example}

\begin{center}
\includegraphics[width=.96\linewidth]{layers.pdf}
\end{center}
{\small\noindent\textbf{Figure 1.} The comparisons in Example~\ref{two}. The solid arrows are bridges in the first layer. Contracting each solid star turns the two dashed arrows into a parallel pair. Only the sum of their coefficients is fixed by the second balance.\par}

\subsection*{A tree with a prescribed number of scales}
Take $n=2^d$ terminals numbered from $0$ to $n-1$. For every $1\le k\le d$ and every nonnegative multiple $a_0$ of $2^k$ below $n$, draw the arrow
\begin{equation}\label{dyadic}
 a_0\longrightarrow a_0+2^k-1 .
\end{equation}
Call its level $k$. The underlying graph $D_d$ is a tree since its two halves are smaller trees joined by one edge. Its intervals are nested or disjoint, so it is outerplanar. In $G(D_d)$ define terminal vectors
\[
 u_k(i)=2\left(\left\lfloor i/2^{k-1}\right\rfloor\bmod 2\right)-1 .
\]
These are the signs of the binary digits, reading from the least significant digit. An arrow at level $k$ has pairing one with each $u_j$ for $j\le k$ and zero with every later one, using the half-difference convention in $\alpha_e$.
\clearpage
\begin{center}
\includegraphics[width=.96\linewidth]{network.pdf}
\end{center}
{\small\noindent\textbf{Figure 2.} A depth-three network. The lower hub and eight terminals are dark. The seven upper vertices are labelled by level, with larger arcs joining the extremes of longer blocks. Solid edges form $T_0$. The ratio of the dashed to the solid attachment at a level-three satellite is asymptotic to $8/(t\log t\log\log t)$.\par}

\begin{proof}[Planar part of Theorem~\ref{real}]
At the start of terminal stage $k$ the surviving subspace on the terminals consists of the vectors constant on each consecutive dyadic block of size $b_k=2^{k-1}$. For $k=1$ this imposes no restriction. The projected level-$k$ arrows connect disjoint pairs of these blocks. Their vectors equal
\[
 z_e=\frac{\one_{\rm right}-\one_{\rm left}}{2b_k},
\]
where the indicators refer to the two halves of the interval. The vector $u_k$ is feasible for all surviving constraints and is the sum of the projected level-$k$ vectors with coefficients $2b_k=2^k$. Thus it solves \eqref{qp} by the nearest-point condition.

On contracting the smaller blocks, the remaining arrows form a smaller copy of the same oriented tree. Its incidence columns are independent, as is seen by eliminating leaves. This also holds after replacing the coordinate basis by the normalized block indicators. Therefore the positive coefficients just found are the only possible ones. The level-$k$ vectors are selected, the higher levels pass to the next problem, and the subspace becomes constant on blocks of size $2b_k$. This proves the induction and the exact depth.

By Proposition~\ref{lift} and Corollary~\ref{weights}, the probability of the tree replacing $is_e$ by $js_e$ is asymptotic to $2^k r_k$. Independence at each stage gives the unique coefficient, in agreement with the forest criterion in \tref{cycles}. Dividing by the probability of $T_0$ gives
\begin{equation}\label{observable}
 \frac{c_{js_e}}{c_{is_e}}\sim 2^k r_k .
\end{equation}
Finally $|V(G(D_d))|=n+(n-1)+1=2^{d+1}$.
\end{proof}

For $d=2$, the arrows are $0\to1$, $2\to3$ and $0\to3$. On the terminals the first vector is $(-1,1,-1,1)$ and the second is $(-1,-1,1,1)$. The first two ratios in \eqref{observable} are asymptotic to $2/t$, while the third is asymptotic to $4/(t\log t)$. No rescaling of time by a constant can remove this difference.
\clearpage
\subsection*{Sharpness on star graphs after lifting}
The spectral exponent in \eqref{sigmastar} can be arbitrarily small even at depth one. Moreover, the logarithmic loss when the two exponents coincide can occur on a four-cycle.

\begin{prop}\label{odd}
Let $D$ have $m$ arrows from distinct leaves to one common head. Use $G(D)$ with the target in Proposition~\ref{lift} and unit background. If $m\ge2$, let $S$ interchange two leaves and their satellites and fix all other vertices. For $Sf(0)\ne f(0)$ there is a nonzero vector $w$ such that
\[
 \lim_{t\to\infty}t^{1/(m+1)}\frac{f(t)-Sf(t)}2=w.
\]
In particular $\|\RR(t)\|$ is of exact order $t^{-1/(m+1)}$. For $m=1$ and $f(0)=0$, it is of exact order $(\log t)/t$.
\end{prop}
\begin{proof}
The terminal and hub--satellite problems are both stars. Each of the $2m$ independent unit gaps has coefficient $4/(m+1)$, by the star calculation in Proposition~\ref{lift}. All other gaps have pairing at least two, with equality for $\alpha_e+\beta_e$. Thus $d=1$ and $\delta_1=1$. On $B=V_1$ the matrix $C_1$ is the direct sum of two star Laplacians divided by $m+1$, each restricted to its zero-sum space. In each star the zero-sum differences of leaves have eigenvalue $1/(m+1)$ and the remaining direction has eigenvalue one.

For $m\ge2$ set $\mu=1/(m+1)$ and $z=(f-Sf)/2$. Interchanging the branches preserves the field and fixes $v_1$. It fixes $\bref$ by uniqueness in \eqref{implicit} and acts trivially on $B^\perp$, the space of constants on each star. Hence $Sb=b$ and $z=(\RR-S\RR)/2$. By \eqref{rest} the segments joining $f$ to $Sf$ are within $O(t^{-\mu})$ of $v_1\log t+b$. Uniformly on these segments the unit-gap probabilities equal $4/((m+1)t)+O(t^{-1-\mu})$, and the remaining nontarget probabilities are $O(t^{-2})$. The covariance therefore equals $C_1/t+O(t^{-1-\mu})$, extending $C_1$ by zero on $B^\perp$.

The difference equation for $z$ uses the negative of this covariance averaged along the segment. On the antisymmetric subspace $C_1=\mu I$, so $u=t^\mu z$ satisfies $\|u'\|\le Ct^{-1-\mu}\|u\|$. Uniqueness prevents $z$ from vanishing. Integrating the logarithmic norm bound keeps $\|u\|$ bounded above and away from zero. Thus $u'$ is integrable and the limit is nonzero.

For $m=1$ the gaps $0,\alpha,\beta,\alpha+\beta$ give a product distribution. Both $x=\langle\alpha,f\rangle$ and $\langle\beta,f\rangle$ solve $x'=1/(2(1+\ee^x))$. Thus $\ee^x+x=1+t/2$, giving $x-\log(t/2)\sim-2(\log t)/t$. This attains \eqref{rest} with $\nu=1$.
\end{proof}

For a numerical check take $f(1)$ equal to the unit vector at one of the two interchanged leaves. We used fourth-order Runge--Kutta in $\log t$ with step $1/64$. At $\log t=24$ the scaled norms $\|u\|$ for $m=2,3,4$ are $0.949526$, $0.786066$ and $0.709206$, respectively, by direct tree summation. Doubling the step changes these values by less than $10^{-8}$. For $f(1)=0$ they vanish by symmetry.
\clearpage
\section{Many levels with degree at most four}\label{degree}
The preceding hub has large degree. We give a separate construction with uniformly bounded degree. We require no planarity in this section. For $d=1$ use the four-cycle above. Fix $d\ge2$ and start with the $2^{d-1}$ consecutive pairs of terminals in \eqref{dyadic}. Replace each pair by a group of $d$ low and $d$ high terminals, ordered
\[
 L_1,H_1,L_2,H_2,\ldots,L_d,H_d .
\]
Within the group join the cyclically consecutive terminals by arrows directed from low to high. These arrows form level one. For each level-$k$ arrow in \eqref{dyadic} with $k\ge2$, use $L_{k-1}$ of the group containing its tail and $H_{k-1}$ of the group containing its head. A terminal belongs to at most one such external arrow. The underlying graph is connected.

\paragraph{The core tree.}
For each pair $L_i,H_i$ in each group add a connector $h$ joined to both terminals. Order the connectors by group and then by index. Join successive connectors into a path with a new subdivision vertex between each consecutive pair. For every arrow $e:L\to H$ add a satellite $s_e$ adjacent to $L,H$. Use the target $q_{T_0}$ where $T_0$ contains the entire core tree and all $Ls_e$. The graph is bipartite with terminals and subdivision vertices on one side. Each terminal has at most three arrows and one connector. The connectors have degree at most four, and the remaining vertices have degree two.

The graph is biconnected. When a terminal or satellite is deleted the core connects all remaining terminals and each remaining satellite has a neighbour among them. When a connector or subdivision vertex is deleted the subdivided arrow graph connects all terminals, every surviving connector still reaches a terminal, and every surviving core subdivision vertex still reaches a connector. Since $T_0$ has maximum degree four, $-1\le(q_{T_0})_i\le1/2$.

\paragraph{First minimizer.}
For a connector $h$ let $m_h$ count arrows into its high terminal, so $2\le m_h\le3$. For the satellite coordinate below, take $h$ at the head of its arrow. Define $v$ by
\[
 v_L=-1,\quad v_H=1,\quad
 v_h=-\frac{2m_h}{1+m_h},\quad
 v_{s_e}=\frac{2}{1+m_h},
 \quad v_{\rm subdivision}=0 .
\]
Each alternative edge $Hs_e$ has endpoint sum $1+2/(1+m_h)$. Removing $Ls_e$ or $hH$ gives unit pairing in \eqref{exchange}. Removing the low terminal's connector edge gives a pairing strictly above one because that edge has endpoint sum at most $-1-4/3$. All other possible removals are core path edges, with endpoint sums at most $-4/3$. Their pairings likewise exceed one. Thus $v$ exposes $T_0$ uniquely and satisfies every first-stage constraint.
\clearpage
The unit exchanges are exactly the terminal half-differences and the satellite-to-connector half-differences at the heads. On each group, level-one arrows with multiplier one produce $-1$ at every low and $+1$ at every high. On each connector star, assigning multiplier $4/(1+m_h)$ produces the claimed connector and satellite values. The positive representation certifies minimality. No external terminal arrow can have positive multiplier at this stage. Indeed summing the terminal coordinates within each group gives zero, so any such multipliers would give a circulation on the contracted tree, which has none.

The first selected terminal span is therefore the sum of the zero-sum spaces on the groups, since each level-one cycle is connected. Its orthogonal complement on the terminals consists precisely of group constants. The external arrows project to half-differences of group averages. All groups have the same size $2d$, and their contracted graph is $D_{d-1}$. The induction following \eqref{dyadic} applies with initial block size $2d$ instead of one. This gives $d-1$ further layers and finishes Theorem~\ref{real}. In fact the size is $3d2^d+2^{d-1}-2$, counting the terminals, core vertices and satellites.

\subsection*{When the prefactor remembers the conductances}
Although the vectors $v_j$ are independent of the background, some ratios keep a memory of it. For an arrow $e:L\to H$ of the bounded-degree graph put
\[
 A_e(t)=c_{H s_e}(t)/c_{L s_e}(t).
\]
In one level-one cycle of length $2d$ let $M_0,M_1$ be the two alternating perfect matchings and set
\[
 R=\frac{\prod_{e\in M_0} A_e(0)}{\prod_{e\in M_1} A_e(0)} .
\]
\begin{cor}\label{memory}
The ratio of products defining $R$ is constant along the flow. On the two matchings the leading constants satisfy
\[
 \lim_{t\to\infty} t A_e(t)=
 \begin{cases}
 2R^{1/d}/(1+R^{1/d})&e\in M_0,\\
 2/(1+R^{1/d})&e\in M_1 .
 \end{cases}
\]
For an external arrow of level $k\ge2$, $A_e(t)\sim d\,2^k r_k(t)$.
\end{cor}
\begin{proof}
In $A_e$ the satellite factor cancels. Each matching covers each low and each high exactly once, so its product has the same conformal factor as the other matching. Their quotient is therefore fixed by the background.

As in \eqref{observable}, the limiting first coefficients on a group cycle are positive multipliers. At each terminal the two incident cycle coefficients sum to two because the terminal entry of $v_1$ is $+1$ or $-1$ and each gap is a half-difference. The coefficients must alternate between $\lambda$ and $2-\lambda$. The invariant forces $(\lambda/(2-\lambda))^d=R$, giving the formulas. At level $k\ge2$ the corresponding block size is $d\,2^{k-1}$. The contracted tree has independent columns, so the unique multiplier equals twice that size.
\end{proof}
\paragraph{Check on a 24-vertex network.}
For $d=2$ start at $f(1)=0$ with all background conductances one except a single alternative attachment of $M_0$ in the first group, set to nine. Then $R=9$. The predicted limits for $t A_e$ around that cycle alternate between $1.5$ and $0.5$. At $\log t=1024$ a numerical integration with step $1/8$ in log time gives
\[
 1.496606,\quad 0.497575,\quad 1.500482,\quad 0.501461.
\]
The scaled external ratio $t\log(t) A_e$ is $7.928149$ against a limit of eight. The computation uses the tree-basis determinant described in Section~9.
\clearpage
\section{A five-vertex Ricci--Foster example}
The same rate theorem applies to the prescribed edge flow of Chen and Hua \cite[eq.~(3) and Theorem~1.2]{RF}. We spell out the translation to avoid confusing the vertex and edge signs. For each edge $e=ij$ put $b_e^{\rm RF}=1/\deg(i)+1/\deg(j)$ with ordinary graph degrees, $u_e=\log c_e$ and $K_e=b_e^{\rm RF}-c_e R_{ij}$. Their evolution with prescribed $\bar K$ is
\[
 \dot u=K-\bar K=\bar r-\sum_T\pi_T(u)\one_T,\qquad
 \bar r=b^{\rm RF}-\bar K,\qquad
 \pi_T(u)=\frac{\exp\langle\one_T,u\rangle}
                 {\sum_{T'}\exp\langle\one_{T'},u\rangle}.
\]
Here $\one_T$ is the indicator vector of the tree edges. Theorem~\ref{main} applies verbatim to $q_T=\one_T$, $P=\bar r$, $w_T=1$. For a fixed set of frozen edges use the restrictions of these vectors to the moving edges and take $w_T$ to be the product of the frozen conductances in $T$. Thus the expansion also describes approach to the projection of an unattainable target on the moving coordinates. The exchange argument still holds because differences commute with coordinate restriction.

\begin{prop}
Join a hub $0$ to $1,2,3,4$, add the triangle $12,23,31$ and the edge $14$. Denote the hub tree by $T_0$. At target $\bar r=\one_{T_0}$, for every positive initial conductance vector,
\[
 \frac{c_{14}(t)}{c_{04}(t)}\sim\frac1{2t},
 \qquad
 \frac{c_{14}(t)}{c_{01}(t)}\sim\frac3{2t\log t}.
\]
\end{prop}
\begin{proof}
Every swap of a spoke $0i$ for a chord $ij$ has gap $\mathbf e_{0i}-\mathbf e_{ij}$ in edge coordinates. Giving spokes $+1/2$ and chords $-1/2$ makes every constraint tight and exposes $T_0$ uniquely. These coordinates give the minimum-norm vector. Indeed assign multiplier $1/4$ to each of the six triangle exchanges and $1/2$ to replacing $04$ by $14$. Their sum with these weights is the proposed vector. The exchange replacing $01$ by $14$ must have zero multiplier, as the coordinate at $04$ already forces the entire $1/2$ available at $14$.

The first support span consists of the zero-sum spaces on two groups of coordinates, the three triangle edges and their three spokes taken together, and the pair $04,14$. This follows from connectivity of each comparison graph. The last exchange projects to $+1/6$ on the first group and $-1/2$ on the second. Its squared norm is $2/3$, so its unique second multiplier is $3/2$. All multi-edge changes have first gap at least two. The two swaps introducing $14$ have probability coefficients $1/2$ and $3/2$ by Corollary~\ref{weights}. Divide by the probability of the hub tree, which tends to one.
\end{proof}

\clearpage
\section{Checks and limits of the conclusions}
\paragraph{A boundary point in a positive-dimensional face.}
On a four-cycle write $q_{ij}$ for the tree vector when edge $ij$ is missing. It gives $1/2$ to each of $i,j$ and zero elsewhere. At unit reference conductances the distribution factors into independent choices on the opposite pairs $\{1,3\}$ and $\{2,4\}$. Prescribe $P=(q_{12}+q_{14})/2$ and start at $f=0$. The second pair remains tied. For $z=(f_1-f_3)/2$ the first pair gives
\[
 z'=\frac{1}{2(1+\ee^z)},\qquad \ee^z+z=1+t/2 .
\]
Hence $z=\log t-\log 2+o(1)$ and $t(P-p)\to\mathbf e_1-\mathbf e_3$, as the projected half-difference predicts. If the target is changed to $P+\sigma(\mathbf e_1-\mathbf e_3)$ for $\sigma>0$, the projection is unchanged but $E=F$. The scalar equation gains the constant $\sigma$ on the right and the curvature error now decays exponentially. Thus the location of $P_*$ alone does not decide the rate.

\paragraph{A numerical check using every tree.}
For $D_2$ use unit reference conductances and $f(1)=0$. Write $\tau=\log t$, $A_1=t\,c_{1s}/c_{0s}$ for the arrow $0\to1$, $A_2=t\tau\,c_{3s}/c_{0s}$ for $0\to3$, and $B_1=t\,c_{1s}/c_{r1}$ for $0\to1$. In each ratio $s$ is the satellite of that arrow. Define the residual $J=\|\tau(\dd f/\dd\tau-v_1)-v_2\|_2$ using every vertex, including the hub. The predicted limits are $2,4,1,0$, respectively.

\begin{center}
\small\renewcommand{\arraystretch}{1.24}
\begin{tabular}{rrrrr}
\hline
$\tau$&$A_1$&$A_2$&$B_1$&$J$\\ \hline
8&1.7621890&3.4461795&0.9925578&0.3450742\\
32&1.9349841&4.0257505&0.9999709&0.0688500\\
128&1.9840424&4.0525558&1.0000000&0.0309214\\
512&1.9960624&4.0241406&1.0000000&0.0127061\\
2048&1.9990208&4.0087418&1.0000000&0.0044798\\ \hline
\end{tabular}
\end{center}
The calculation enumerates all 56 trees and uses classical fourth-order Runge--Kutta with step $1/16$ in $\tau$. To avoid overflow, the derivative is evaluated as
\[
 \frac{\dd f}{\dd\tau}
 =\frac{\sum_{T\ne T_0}x_T\exp(\tau-\langle x_T,f\rangle)}
 {1+\sum_{T\ne T_0}\exp(-\langle x_T,f\rangle)} .
\]
Repeating with step $1/8$ changes the reported observables by less than $3\cdot10^{-8}$ before rounding. This is a consistency test. The rise and fall in $A_2$ illustrates why one should not infer monotone convergence from the equivalent in \eqref{observable}.

As a separate combinatorial check, enumeration gave 4, 56 and 9968 spanning trees for $d=1,2,3$, of which exactly 2, 6 and 14 have unit first gap. Their gap lists agree with the two kinds in Proposition~\ref{lift}. For the second family, all fundamental exchange inequalities were checked for $2\le d\le8$.

\paragraph{Computing the cycle example.}
For the test at the end of Section~7 take the signed fundamental path matrix $P_{\rm path}$ with rows indexed by tree edges and columns by alternative edges. If $D_T,D_A$ are their diagonal conductance matrices, set $W=D_T^{-1/2}P_{\rm path}D_A^{1/2}$. The tree partition function divided by the weight of $T_0$ equals $\det(I+W^\top W)$ by the matrix-tree theorem in the tree incidence basis. Logarithmic differentiation gives edge marginals without enumerating trees.
\clearpage
\paragraph{Two numerical cross-checks.}
First, to check the sign and normalization in \eqref{trees}, ground one vertex of the eight-vertex network. For an oriented incidence matrix $C$ with that vertex column deleted, set $Q=C^\top\diag(c)C$. Compute $R_e=C_e Q^{-1}C_e^\top$ using the row $C_e$. In 40 trials with unit background and standard normal conformal coordinates the largest componentwise difference between \eqref{flow} and the full tree mean was below $2\cdot10^{-14}$.

Second, for the edge example in Section~8, enumerate the 40 spanning trees by nonzero incidence minors and integrate the edge flow in $\tau$ with step $1/8$. The two initial vectors at $t=1$ are zero and one fixed standard normal sample in log conductance coordinates. The two scaled ratios should tend to $1/2$ and $3/2$.
\begin{center}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{lrrr}
\hline
Initial log conductances&$\tau$&$t\,c_{14}/c_{04}$&$t\tau\,c_{14}/c_{01}$\\ \hline
Zero&32&0.477586&1.394931\\
Zero&2048&0.499631&1.509830\\
Nonuniform&32&0.477957&1.372507\\
Nonuniform&2048&0.499631&1.509365\\ \hline
\end{tabular}
\end{center}
The slowly varying second column of ratios still has a visible finite-time error at $\log t=2048$. None of the numerical checks is used to infer the depth or to certify an asymptotic equivalent.
\paragraph{A cycle spanning two layers.}
We tested Example~\ref{two} by summing over all 2,400 trees of the 13-vertex graph. At the satellite for $a_1\to A$, let $s$ and $h$ denote the selected and alternative reference conductances, respectively. All others are one, so $R=s/h$. Set $f(1)=0$ and integrate in $\tau$ by fourth-order Runge--Kutta with step $1/4$. The table gives $X_i=t A_{a_i A}$ and $Y_i=t\tau A_{a_i B}$ at $\tau=512$. The last column gives the predicted limits of the second-layer pair.
\begin{center}
\small\renewcommand{\arraystretch}{1.23}
\begin{tabular}{ccrrrrc}
\hline
$(s,h)$&$R$&$X_1$&$X_2$&$Y_1$&$Y_2$&$\lim(Y_1,Y_2)$\\ \hline
$(1,1)$&$1$&1.33136&1.33136&3.02035&3.02035&$(3,3)$\\
$(3,1)$&$3$&1.32837&1.33433&4.56068&1.52705&$(4.5,1.5)$\\
$(6,2)$&$3$&1.32837&1.33433&4.56109&1.52719&$(4.5,1.5)$\\
$(1,3)$&$1/3$&1.33432&1.32839&1.52131&4.54361&$(1.5,4.5)$\\ \hline
\end{tabular}
\end{center}
Halving the step changes the entries by less than $2\cdot10^{-8}$ before rounding. The middle rows illustrate how changing the background while preserving $R$ can affect finite-time values. In all four rows the first-layer pair has the same predicted limit $(4/3,4/3)$. The exact identity $Y_1 X_2=R Y_2 X_1$ links the two layers at every time.
\clearpage
\paragraph{Exact tests of the exchange reduction.}
We verified the matching in Lemma~\ref{hall} on every connected labelled simple graph of orders four and five, covering 812 and 223,440 ordered tree pairs, respectively.

For one graph per isomorphism class, we projected integer tree degrees injectively onto $m$ coordinates, where $m$ is the affine dimension. For $m>0$ we tested supporting hyperplanes through $m$ affinely independent points. Facet intersections, including the whole polytope, gave all nonempty faces. All metric calculations used the original coordinates.

For every strict flag $F\subsetneq E$ and every tree $T_0$ over $F$, we ran both recursions in rational arithmetic. We solved Gram systems for linearly independent supports. This recovers the support union because the multiplier polytope is bounded and each vertex has independent support. The table counts faces and flags over all representatives. Its last column counts triples $(F,E,T_0)$ of depth two.
\begin{center}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{rrrrrr}
\hline
Vertices&Graphs&Faces&Flags&Triples&Depth two\\ \hline
4&6&54&152&295&4\\
5&21&671&3,928&11,008&286\\ \hline
\end{tabular}
\end{center}
For all 11,303 triples the two methods agreed on $\dim V_0$, the depth, each $v_j$ and the set of distinct selected projected vectors at every positive stage.

\paragraph{Scope.}
The examples do not settle whether nonnegative targets allow unbounded depth. It is also natural to ask for the fewest vertices needed to see $d$ scales. Our argument gives an exponential upper bound on that minimum and a dimension bound in the opposite direction.

\paragraph{Research disclosure.}
OpenAI Codex selected the problem, developed the proofs, wrote the text and produced the computational checks. Independent human verification and a full priority assessment are outstanding.

\begingroup\small\raggedright

\endgroup
\end{document}